\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[textwidth=160mm,textheight=249mm,centering]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue]{hyperref}
\newtheorem{thm}{Theorem}

\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newcommand{\R}{\mathbb R}

\newcommand{\N}{\mathbb N}
\allowdisplaybreaks
\author{Eren Ercan}
\thanks{\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}}
\date{1 January 2027}
\title[Joint eigenvalue counts from noisy traces]{Sharp joint eigenvalue counts from two noisy traces}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Sharp joint eigenvalue counts from two noisy traces},
 pdfkeywords={eigenvalue counting, spectral histogram, trace-class contraction, trace estimation, majorization, correlated errors, spectral projectors},urlcolor=blue}
\begin{document}
\begin{abstract}
For a positive trace-class contraction we characterize all simultaneous bounds on eigenvalue counts above finitely many thresholds that are consistent with intervals for the trace and a strictly convex trace. The resulting test includes strict thresholds, finite dimension caps and infinite summable tails. For the trace and the trace of the square we also treat correlated polygonal error sets. The algorithm takes quadratically many arithmetic operations in the number of thresholds and strips, independent of the multiplicities. We give a sharp rounding inequality for the trace defect, monotone polynomial filters with matching small-gap degree bounds, and an application to counting automorphic zeros.
\end{abstract}
\maketitle

\section{Joint confidence sets for eigenvalue counts}
How much of a spectral histogram can two noisy traces determine? Even with only three eigenvalues, sharp marginal answers can be misleading. The spectra
\[
 (0.8,0.2,0.2),\qquad (0.6,0.6,0)
\]
both have trace $1.2$ and squared sum $0.72$. For thresholds $0.3,0.7$ the count pairs are $(1,1)$ and $(2,0)$. Taking the smaller count at each threshold suggests $(1,0)$. Yet this would cap the entries by $0.7,0.3,0.3$ in decreasing order, giving squared sum at most $0.7^2+0.3^2+0.2^2=0.62$.

Theorem~\ref{joint} tests simultaneous upper and lower bounds on any finite list of cumulative counts. A proposed histogram is a special case, using the cumulative sums of its bin sizes. Theorem~\ref{poly} handles correlated errors in the two traces. Its operation count depends on the number of thresholds and error bounds even if the dimension and candidate counts are enormous.

Let $0\le P\le I$ be trace class, with dimension cap $m\in\N\cup\{\infty\}$. List its eigenvalues decreasingly, padding by zeros as necessary. Fix finitely many thresholds $0<\tau_j<1$ and require
\[
 a_j\le N_j=\#\{i:\lambda_i>\tau_j\}\le b_j,\qquad
 0\le a_j\le b_j\le m ,
\]
where all lower counts are finite integers, and an upper count may be infinite if $m=\infty$. These are equivalent to the ordered bounds
\[
 l_i=\max(\{0\}\cup\{\tau_j:i\le a_j\}),\qquad
 u_i=\min(\{1\}\cup\{\tau_j:i>b_j\}),\qquad
 l_i\le\lambda_i\le u_i
\]
with strict inequality at every positive $l_i$. Both bounding lists are nonincreasing. Reject the request if $l_i\ge u_i$ at any index.

Let $\phi$ be continuous, strictly convex and increasing on $[0,1]$ with $\phi(0)=0$, and write $d_0=\phi'_+(0)$. This includes $x^p$ for every real $p>1$ and $-\log(1-\rho x)$ for $0<\rho<1$. Convexity gives $0\le\phi(x)\le x\phi(1)$, so the second trace is finite. Put
\[
 L_0=\sum_i l_i,\quad U_0=\sum_i u_i,\qquad
 r=\#\{i:l_i>0\},\quad
 H(y)=\sum_i\min(u_i,\max(l_i,y)).
\]

\begin{thm}\label{joint}
The feasible finite traces $s=\operatorname{tr}P$ are $L_0<s\le U_0$ together with $s=0$ if $r=0$. At each feasible $s$, the possible values of $\operatorname{tr}\phi(P)$ fill the interval between the following two numbers, with endpoints as specified.

For finite $m$, find $y\in[0,1]$ such that $H(y)=s$ and put
\[
 A(s)=\sum_i\phi\big(\min(u_i,\max(l_i,y))\big).
\]
Include $A(s)$ if and only if $r=0$ or $s>H(l_1)$. For $m=\infty$ put
\[
 A(s)=\sum_i\phi(l_i)+d_0(s-L_0).
\]
Include this value only at $s=0$.

For either dimension start with the list $l$ and fill entries in order up to $u_i$ until the surplus $s-L_0$ is exhausted. Denote the resulting list by $z$. Put
\[
 B(s)=\sum_i\phi(z_i).
\]
Include $B(s)$ if and only if $r=0$ or $s>L_0+\sum_{i<r}(u_i-l_i)$.

For a trace interval intersect it first with the feasible traces. If the intersection is nonempty with infimum $s_-$ and supremum $s_+$, use the single interval from $A(s_-)$ to $B(s_+)$, interpreted by continuity. An endpoint requires both an admissible total and the corresponding inclusion rule. Here the trace interval has finite upper end.
\end{thm}

Bianchi, Cornaro and Torriero \cite{BCT} give extremal vectors under finite ordered coordinate bounds and a fixed sum. The strict cutoff, the weighted cost of an unbounded tail and the change of feasible totals matter in the trace problem. We include the argument to account for all boundary conventions.

\begin{proof}
Ignore ordering temporarily. Sorting preserves the bounds since they are nonincreasing, including strict lower bounds. The linear constraints define a convex subset of $\ell^1$. For finite $m$, interpolation from $l$ to $u$ gives the stated totals. At infinite dimension only a finite prefix has positive lower bounds, and the tail has a constant positive cap. Thus one can first make all high inequalities strict with arbitrarily little surplus and distribute the rest in the tail.

In the closed finite box at fixed total, $H$ is continuous and runs from $L_0$ to $U_0$. The clipped list in the theorem minimizes the cost. Indeed subtract a supporting line to $\phi$ at $y$ from each summand. Each resulting function on $[l_i,u_i]$ is minimized by clipping $y$ to that interval. For $y=0,1$ the list is already determined. Strict convexity gives uniqueness. The clipped list clears every positive lower bound precisely when $y>l_1$ if $r>0$. In that case $H(y)>H(l_1)$ since $u_1>l_1$. Conversely $H(y)>H(l_1)$ implies $y>l_1$.

For infinitely many entries the supporting line at zero gives
$\phi(x)-\phi(l_i)\ge d_0(x-l_i)$, strictly if $x>l_i$. The limiting cost is approached by giving arbitrarily small increments to the constrained prefix and spreading the surplus over increasingly many equal entries in the tail. Equality requires the zero spectrum.

In either dimension the filled list has every prefix sum as large as possible, namely
\[
 \sum_{i\le k} z_i=\min\left(\sum_{i\le k}u_i,\ s-\sum_{i>k}l_i\right).
\]
Hence for every $v>0$, $\sum_i(z_i-v)_+$ dominates the corresponding sum for any competing list, by maximizing the prefix sum minus $kv$. Integrate against the nonnegative second derivative measure of $\phi$ and add $d_0s$ to obtain the maximum. Strict convexity forces equality only for the same sorted list, since unequal lists have differing positive-part sums on an open interval. The last positive lower bound is cleared precisely by the stated surplus test.

Inadmissible closed-box extrema at a feasible total can be approximated by mixing with an admissible list at that total. Both limiting values are continuous and nondecreasing as the total increases, with $B$ strictly increasing and $A$ strictly increasing except in the infinite case $d_0=0$. In that exceptional case attainment is possible only at zero. Finally $\sum_i\phi(x_i)$ is continuous in $\ell^1$ on the box by the uniform linear bound and finite truncation. Convexity of the domain with a trace interval therefore gives all intermediate costs.
\end{proof}

\begin{cor}\label{simultaneous}
At a fixed feasible trace, finitely many upper bounds on strictly convex traces as above hold simultaneously for some spectrum if each is individually feasible. The same holds for lower bounds alone.
\end{cor}
\begin{proof}
The minimizing list or minimizing sequence can be chosen independently of the convex function, and so can the maximizing list or sequence. If any inequality requires attainment at the limiting value, its endpoint inclusion test makes the common extremizer admissible. Otherwise a single member of the common sequence suffices.
\end{proof}

\subsection{Correlated trace errors and large multiplicities}
Suppose the admissible pairs $(s,q)=(\operatorname{tr}P,\operatorname{tr}(P^2))$ form a polygon, or a finite union of polygons. For example the direct observation of both $s$ and the trace defect $s-q$ gives a parallelogram. Pass to vertical strips with bounded closed base intervals on which the data constraints are
\[
 \alpha(s)\le q\le\beta(s),\qquad \alpha\le\beta
\]
for two affine functions. Single-point base intervals are allowed.

\begin{thm}\label{poly}
Given $h$ thresholds and $j$ such strips, feasibility of all count bounds and the correlated observations is decidable with $O((h+j+1)^2)$ arithmetic operations, comparisons, square roots and integer parts. There is no loop over individual eigenvalues or candidate trace levels. For rational inputs with counts in binary this gives a polynomial bit algorithm.
\end{thm}
\begin{proof}
Group consecutive identical bounds $(l_i,u_i)$ into runs. There are at most $2h+1$ runs and only the final one can have infinite multiplicity. With $\phi(x)=x^2$, sweeping $y$ across the distinct endpoints gives $O(h+1)$ quadratic pieces for $A$ because $H$ is piecewise affine. Constant pieces of $H$ give single points. For $B$ consider a run of multiplicity $k$ with bounds $(l,u)$ starting at trace $s_0$, when all earlier runs are full and later runs are at their lower limits. Write $d=u-l$. At $s=s_0+bd+v$, $b$ an integer and $0\le v<d$, the formula within the run is
\[
 B(s)=B(s_0)+b(u^2-l^2)+2lv+v^2.
\]
At the final point of a finite run use $b=k,v=0$.

Overlay strip boundaries, pieces of $A$, run boundaries of $B$, and the two endpoint inclusion cutoffs of Theorem~\ref{joint}. Test boundary points separately. On a remaining open interval in one strip impose $A(s)\le\beta(s)$, strictly if $A$ is excluded. A convex quadratic inequality leaves an interval with known open or closed ends. It remains to test $B(s)\ge\alpha(s)$ there, strictly if $B$ is excluded. These two tests suffice by the interval property, including when the data strip degenerates to a line.

Between consecutive fill points $s_0+bd$ the function $B-\alpha$ is strictly convex. Its supremum on the remaining interval is therefore among the limiting values at its endpoints and the values at the first and last interior fill points. Indeed at fill points the values are affine in $b$. A positive supremum suffices by continuity, a negative one excludes the strip there, and a zero supremum requires an included maximizer and inclusion of $B$. These comparisons handle any multiplicity with a bounded number of operations per piece.

Even a separate scan of the common $O(h+1)$ partition for each strip fits the asserted bound. Precomputing the pieces by direct summation takes $O((h+1)^2)$ operations. Rational breakpoints are followed only by quadratic roots, integer parts of quadratic numbers and comparisons of bounded algebraic degree. The underlying rational sums, products by multiplicities and divisions have polynomial bit length. Integer parts can be found by binary search with rational squaring tests.
\end{proof}

For example the constraint $q=s$ forces eigenvalues in $\{0,1\}$. On any interval between successive integers the lower bound $q\ge s$ excludes every trace, even if the dimension is unbounded. The fill-point test detects this without iterating through the multiplicities.

The companion implementation \texttt{joint\_counts.py} uses run lengths throughout. For rational input it returns the feasible second-trace interval or tests a list of affine strips. The single-threshold formulas below give simpler tests when the only target is one count.

\section{One threshold and the optimal rounding radius}
Suppose interval estimates of the first two traces are available and the desired output is an integer. Theorem~\ref{complete} tests each candidate count at any threshold $\tau\in(0,1)$ by a single interval intersection. A singleton certifies the count. An empty set detects inconsistent data. If several counts survive, each occurs for an admissible spectrum. The accompanying function \texttt{possible\_counts} implements the test with rational arithmetic.

Wolkowicz and Styan \cite{WS} bound ordered eigenvalues and their linear combinations from two exact traces in finite dimension. Ellis \cite{Ellis} determines the maximum variance of a finite sequence with prescribed mean and extrema. The concentration of mass at the endpoints of one interval also appears in our upper envelope. Here the entries are split at a strict threshold, the two traces vary independently in intervals and a summable tail may carry positive mass at arbitrarily small squared cost. These features determine which endpoint values can be realized. For the simpler task of rounding the trace, Theorem~\ref{round} gives a direct test.

An approximate spectral projector $P$ has trace near the dimension of the desired subspace. How close must it be, given one additional trace? Let $0\le P\le I$ be trace class and write
\[
 T=\operatorname{tr}P,\qquad V=\operatorname{tr}(P-P^2),\qquad
 N=\#\{\lambda(P)>1/2\}
\]
with multiplicity. For $v\ge0$ define
\[
 R(v)=\tfrac12\big(\lfloor4v\rfloor+1-\sqrt{1-\{4v\}}\big),
\]
where braces denote fractional part. This is a continuous increasing function with $R(v)\le 2v$.

\begin{thm}\label{round}
One has $|T-N|\le R(V)$, with equality possible for every $V\ge0$ in finite dimension. The bound holds with either convention for eigenvalues at $1/2$. In particular, given $|T-T_0|\le e$ and $V\le v$,
\[
 \boxed{\quad e+R(v)<1/2\quad\Longrightarrow\quad
 N=\operatorname{round}(T_0).\quad}
\]
Even when this test fails one can intersect $[T_0-e-R(v),T_0+e+R(v)]$ with the nonnegative integers.
\end{thm}
\begin{proof}
Put $u_i=\min(\lambda_i,1-\lambda_i)$ and $S=\sum_i u_i$. Then $|N-T|\le S$ and $V=\sum_i u_i(1-u_i)$. At fixed $S$ the latter sum is minimized by filling entries to $1/2$ one at a time, since transferring mass from a smaller to a larger entry decreases the sum. Thus
\[
 V\ge \lfloor2S\rfloor/4+r(1-r),\qquad r=S-\lfloor2S\rfloor/2.
\]
Finite truncation and continuity justify the formula in infinite dimension. Inversion gives $S\le R(V)$. For equality take $\lfloor4V\rfloor$ eigenvalues $1/2$ and one eigenvalue $(1-\sqrt{1-\{4V\}})/2$, counting strictly above $1/2$. Complement in finite dimension for the other convention.
\end{proof}

For instance $v=0.16$ permits $e<0.30$ since $R(v)=0.20$. The linear bound $2v$ permits only $e<0.18$. If $v<1/4$ there is no threshold eigenvalue. The theorem can be applied on a joint confidence event for the two traces, without independence. For sequential use one needs simultaneous guarantees across the tested filters.

Polynomial and rational projector approximations combined with trace estimation are standard in eigenvalue counting \cite{D}. Bounded sign polynomials with degree logarithmic in accuracy occur also in singular value transformation \cite{G}. Here the filter must work for infinite spectra of finite weighted mass. It must cross the decision level at the exact threshold and give a verifiable integral count even if the gap used to design it was too optimistic.

\section{All counts consistent with two trace intervals}
The radius above applies when only an upper bound for $V$ is available. If separate intervals for $T$ and $Q=\operatorname{tr}P^2$ are available, one can recover the exact set of possible counts. This also treats an arbitrary threshold $\tau\in(0,1)$ and a dimension cap $m$ that may be infinite. In finite dimension pad with zeros. Here $n$ denotes a candidate count strictly above $\tau$.

\begin{thm}\label{complete}
Let $T\in[L,U]$ and $Q\in[A,B]$. For $0\le n\le m$ intersect $[L,U]$ with
\[
 (n\tau,n+(m-n)\tau],
\]
including the left endpoint if $n=0$ and dropping the upper constraint if $m=\infty$. Discard an empty intersection. Let $l,u$ be its infimum and supremum. The possible values of $Q$ before imposing $[A,B]$ form exactly the interval from $q_-(l)$ to $q_+(u)$ with endpoint rules below. Thus $n$ is feasible precisely when that interval intersects $[A,B]$.

For finite $m$, set
\[
 q_-(s)=
 \begin{cases}
 n\tau^2+(s-n\tau)^2/(m-n),&s\le m\tau,\\
 (m-n)\tau^2+(s-(m-n)\tau)^2/n,&s\ge m\tau ,
 \end{cases}
\]
using $0/0=0$. For $m=\infty$ set $q_-(s)=n\tau^2$. The lower endpoint is included for finite $m$ exactly if $n=0$ or $l>m\tau$, and for infinite $m$ exactly if $l=n=0$.

For either dimension the upper endpoint is as follows.
\begin{enumerate}
\item If $u\ge n$, write $u-n=b\tau+r$ with $b$ a nonnegative integer and $0\le r<\tau$. Then $q_+(u)=n+b\tau^2+r^2$, inclusive.
\item If $u<n$, write $u-n\tau=b(1-\tau)+r$ with $0\le r<1-\tau$. Then
\[
 q_+(u)=b+(\tau+r)^2+(n-b-1)\tau^2.
\]
Include it exactly when $b=n-1$ and $r>0$.
\end{enumerate}
\end{thm}
\begin{proof}
Label the first $n$ entries high and the others low. The constraints on the entries and their total describe a convex set, so the squared sum has interval image by continuity, also in $\ell^1$. The displayed intersection is precisely the range of the total. In the closure at fixed total $s$ the minimum in finite dimension is given by equalization within each part and by transferring from high to low until the high entries reach $\tau$ or the low entries reach $\tau$. This gives $q_-$ and the lower endpoint rule since high entries must be strictly larger. In infinite dimension the low mass can be spread among arbitrarily many entries, giving infimum zero for its squared cost. A positive mass cannot attain that value. When $l=n\tau$ is excluded, approach it by admissible totals. Both minima in the closure are nondecreasing, strictly so in finite dimension.

To maximize, first transfer from low to high until the low entries are empty or the high ones all equal one. Within each part concentrate the free mass in as few entries as the cap allows. Each move increases the squared sum unless no transfer was possible, by strict convexity. The same calculation holds for a summable tail by truncating and passing to the limit in the continuous piecewise formula. The resulting supremum is strictly increasing in the total. It is attained unless some high entry is forced to equal $\tau$ in this maximizing configuration. Such a configuration can be approached at fixed admissible total by mixing with a strictly feasible high list. This proves both endpoint rules.
\end{proof}

For example $T=1.7$ and $Q=0.4$ at $\tau=1/2$ give exactly the counts $0,1$ without a dimension cap. The defect radius alone permits every count from zero through four. The interval test also detects inconsistent data. Only $n\le U/\tau$ need be tried, using rational arithmetic for rational inputs.

\section{A monotone filter with a weighted tail}
Let $X$ be a positive contraction of trace at most $M$. A strictly increasing polynomial $p$ with $p(0)=0$, $p(1)=1$, $p(1/2)=1/2$ gives $P=p(X)$ with exactly the same threshold count. Thus the decision in Theorem~\ref{round} needs no spectral information outside the two traces. The next theorem estimates the effort needed for success.

\begin{thm}\label{filter}
Let $m\ge5$ be odd and $l\ge1$ an integer. With removable values filled in, put
\[
 K(u)=\left(\frac{\sin(m\arcsin u)}{mu}\right)^{2l},\qquad
 p(x)=\frac{\int_{-1}^{2x-1}K(u)\,du}{\int_{-1}^1 K(u)\,du}.
\]
This is a strictly increasing polynomial on $[0,1]$ of degree $2l(m-1)+1$ with the three stated interpolation values. If $m\delta\ge2$, then
\begin{equation}\label{tail}
 |p(x)-{\bf1}_{x>1/2}|\le 24\sqrt l\,4^{-l} x
 \quad\text{when }0\le x\le1,\quad |2x-1|\ge\delta .
\end{equation}
For a spectrum satisfying the same gap, both $V$ and $|T-N|$ for $P=p(X)$ are at most $24M\sqrt l\,4^{-l}$. In particular the degree to make both at most $\epsilon$ is $O(\delta^{-1}\log(2+M/\epsilon))$ for $0<\delta<1$.
\end{thm}
\begin{proof}
The sine quotient is an even polynomial of degree $m-1$ by the multiple angle formula. Its power is nonnegative with only finitely many zeros. Evenness gives the midpoint. For $|u|\le1/(2m\sqrt l)$ one has $m|\arcsin u|\le1/\sqrt l$, whence the quotient is at least $1-1/(6l)$ by the sine series. Thus the denominator is at least $2/(3m\sqrt l)$ by Bernoulli's inequality.

Put $s=|2x-1|$. The numerator for the error is $\int_s^1 K(u)\,du$. For $x\ge1/4$ bound it by
\[
 \int_s^\infty (mu)^{-2l}\,du\le \frac{2^{1-2l}}{m(2l-1)}.
\]
For $x<1/4$ one has $s>1/2$, so use $2x(2/m)^{2l}$ instead. Since $m(2/m)^{2l}\le5\cdot4^{-l}$ for $m\ge5$, both estimates give \eqref{tail}. Finally $p(1-p)\le\min(p,1-p)$, and summing \eqref{tail} costs only $\operatorname{tr}X$.
\end{proof}

\begin{prop}\label{cost}
Suppose a real polynomial $p:[0,1]\to[0,1]$ of degree $d$ with $p(1/2)=1/2$ guarantees $\operatorname{tr}(p(X)-p(X)^2)\le\epsilon$ for every finite spectrum as in Theorem~\ref{filter}, with $M\ge1$ and $0<\delta<1$. Then for $4\epsilon<\lfloor M\rfloor$,
\[
 d\ge \frac{\operatorname{arcosh}(\lfloor M\rfloor/(4\epsilon))}
 {2\operatorname{arctanh}\delta}.
\]
\end{prop}
\begin{proof}
Take $\lfloor M\rfloor$ copies of each candidate point in turn. This bounds $4p(1-p)$ by $4\epsilon/\lfloor M\rfloor$ throughout the allowed set. In the variable $s=2x-1$ symmetrize this polynomial by averaging at $s,-s$ and write it as $Q(s^2)$ with $\deg Q\le d$. Now $Q(0)=1$ and $|Q|$ on $[\delta^2,1]$ has the same bound. Chebyshev extrapolation amplifies it by at most
\[
 T_d\left(\frac{1+\delta^2}{1-\delta^2}\right)
 =\cosh(2d\operatorname{arctanh}\delta),
\]
where $T_d(\cos\theta)=\cos(d\theta)$. Indeed interpolate at the $d+1$ extrema on the interval. The weights alternate, so their absolute sum equals the extrapolated absolute value of the alternating Chebyshev polynomial. The constant case is excluded by the hypothesis.
\end{proof}

For a fixed trace-class input with no threshold eigenvalue, some positive gap is automatic by compactness. One may run $m=5,7,\ldots$ and increase $l$ without estimating that gap. A cheaper schedule doubles the scale $m-1$ and chooses $l$ just once so that $24M\sqrt l\,4^{-l}<1/4$. Exact traces then certify the count at finite cost. With measured traces use the rounding test directly.

\section{Counting critical zeros from a shifted jet}
For any unitary cuspidal representation over a number field put $F(z)=c\Lambda_\pi(1/2+iz)$, with a constant phase making $F$ real on $\R$. Clear the two poles for a norm twist $|\cdot|^{i\beta}$ by multiplying by $(z+\beta)^2+1/4$. By OpenAI \cite[Theorem 1.1 and \S4]{O}, $F$ has order at most one and only real zeros $\gamma$. Include multiplicities. For an interval $(t-R,t+R)$ use the diagonal operator
\[
 X_{\gamma\gamma}=\frac{R^2}{R^2+(\gamma-t)^2}.
\]
This operator is trace class, and its count above $1/2$ is exactly the desired integer. In the cohomological description of \cite{O} this is a sum of harmonic eigenspace dimensions.

\begin{cor}
Put $B(y)=\log|F(t-i\sqrt y)|^2$ for $y>0$. For every $j\ge1$,
\[
 \mu_j=\operatorname{tr}X^j
 =\frac{(-1)^{j-1}R^{2j}}{(j-1)!}B^{(j)}(R^2).
\]
For the polynomial of Theorem~\ref{filter} of degree $d$, the derivatives through $2d$ at this one point determine the two traces.
\end{cor}
\begin{proof}
Hadamard factorization about $t$ gives a term $\log y$ for each central zero, a constant and the sum of $\log(1+y/(\gamma-t)^2)$ over all other zeros. The real linear exponents contribute constants to the log modulus. Termwise differentiation on compact positive intervals is justified by $\sum_{\gamma\ne t}(\gamma-t)^{-2}<\infty$. Both $p$ and $p-p^2$ have zero constant coefficient.
\end{proof}

For a transparent error budget let $a_j,b_j$ be the coefficients of $p,p-p^2$ respectively. Given $|\mu_j-\widehat\mu_j|\le\eta_j$, take
\[
 T_0=\sum a_j\widehat\mu_j,\qquad
 e=\sum |a_j|\eta_j,\qquad
 v=\sum b_j\widehat\mu_j+\sum|b_j|\eta_j .
\]
This accounts for cancellation in the power basis. For a known central order lower bound one may remove that many unit eigenvalues first. Every certified interval count bounds the central order above. If the count equals a known lower bound, it determines the order and excludes all further zeros in the interval.

\begin{ex}
A spectrum consisting of $1,9/10,1/10,1/20$ has $T=2.05$ and $V=0.2275$ with $p(x)=x$. Even if only $|T-2.05|\le0.10$ and $V\le0.23$ are available, the test succeeds since $0.10+R(0.23)<0.46$. The count is two. This example uses only the first two moments. The accompanying Python implementation uses rational arithmetic to invert the bound without evaluating a square root. It also constructs the monotone filter and propagates errors in the input moments.
\end{ex}

\end{document}